\documentclass[11pt]{article}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdftitle={Sharp Period Bounds, Causal Completeness and Homogeneous Instability in Closed Cyclic Cosmologies},pdfauthor={Rafik Zeraoulia}}
\newtheorem{theorem}{Theorem}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\Ric}{\operatorname{Ric}}

\title{Sharp Period Bounds, Causal Completeness and Homogeneous Instability in Closed Cyclic Cosmologies}
\author{\textbf{Rafik Zeraoulia}\textsuperscript{1,2}\\[4pt]
\small\begin{minipage}{0.90\textwidth}\centering
\textsuperscript{1}Department of Mathematics, Faculty of Matter Sciences and Computer Science, University of Djilali Bounaama, Khemis Miliana 44225, Algeria\\[3pt]
\textsuperscript{2}Laboratory of Pure and Applied Mathematics, Amar Teledji University, Laghouat 03000, Algeria
\end{minipage}}
\date{26 December 2026 \quad (Preprint, version 4)}
\begin{document}
\maketitle
\begin{abstract}
Inspired by the Holy Qur'an's invitation to reflect on creation, we investigate smooth positive periodic scale factors in spatially closed FLRW spacetimes in classical general relativity. At fixed expansion contrast, variational and differential comparison arguments yield sharp conformal-period infima under averaged null, null and dominant energy conditions. We establish two-sided causal geodesic completeness for positive bounded reciprocal scale factors, and analyze an exact harmonic family exhibiting strict null energy, a sharp family-specific dominant-energy threshold, compact Cauchy slices, bounded curvature and trapped equatorial spheres. This illustrates the scope of Penrose's singularity theorem; the noncompact Cauchy-surface hypothesis is not met. For a strictly rolling single canonical scalar, an exact positive normal form yields a quantitative lower bound on the homogeneous Floquet multiplier and a hyperbolic instability theorem. We distinguish background regularity from perturbative stability and discuss an alternative matter realization. A public Lean 4 companion repository independently passes all twelve standalone source checks on GitHub Actions, with 138 printed axiom audits covering 89 distinct declaration names. The checked statements include selected algebraic, ordinary differential equation, topological and reduced geodesic results; the full Lorentzian geometric arguments and the complete sharpness theorem remain classical proofs.
\end{abstract}

\noindent\textbf{Formal verification.} \href{https://github.com/Riemann15/Cyclic-Cosmology-Lean}{Public Lean source repository} $\mid$ \href{https://github.com/Riemann15/Cyclic-Cosmology-Lean/actions/runs/52026699458}{Successful GitHub Actions run}.
This AI-assisted research preprint distinguishes kernel-checked reduced statements from classical geometric and analytic arguments. Independent mathematical review and priority assessment remain necessary.

\section{The majesty of the Holy Qur'an: motivation and scope}
The primary spiritual inspiration of this research is the majesty of the Holy Qur'an, which, in the author's faith, is the revelation of Allah, the Creator and Sustainer of the universe. Its invitation to reflect on the heavens, the order of creation, and the limits of human knowledge encourages a pursuit of mathematics and cosmology grounded in intellectual humility, careful observation, and rigorous reasoning. The following passages are particularly meaningful to this investigation.

\begin{itemize}
\item \textbf{Surah Al-Anbiya (21:104).} The verse describes the folding of the heaven and the renewal of creation by Allah. In its eschatological context, it expresses divine power over creation. It also inspires a mathematical question: under what conditions can a cosmological geometry undergo contraction and renewed expansion without a singularity?
\item \textbf{Surah Al-Mulk (67:3--4).} The verses invite humanity to look repeatedly at the heavens and reflect on the order of the creation of the Most Merciful. For the author, this invitation motivates careful examination of physical assumptions, mathematical proofs, and independent verification.
\item \textbf{Surah Ibrahim (14:48).} The verse speaks of the transformation of the earth and heavens on the Day of Judgment. It reminds the author that the present cosmic order need not exhaust the possibilities of creation.
\end{itemize}
The verse descriptions above are paraphrases of the cited passages, not equations or predictions extracted from scripture. They may be consulted in the Holy Qur'an at \href{https://quran.com/21/104}{21:104}, \href{https://quran.com/al-mulk/3-6}{67:3--4}, and \href{https://quran.com/14/48}{14:48}. The author regards this inspiration as an opportunity to honor the Holy Qur'an through the honest pursuit of knowledge. Closed periodic FLRW geometry is a mathematical modeling choice: no verse is claimed to specify periodicity, a spatial curvature, or a matter equation of state. The mathematical claims must follow from clearly stated hypotheses and independently checkable proofs, while empirical claims require physical evidence.

Penrose's theorem \cite{penrose} and the Hawking--Penrose theorem \cite{hp} establish geodesic incompleteness under precise hypotheses. The closed cosmologies studied here have compact Cauchy hypersurfaces and therefore do not meet the noncompact Cauchy-hypersurface hypothesis of the modern Penrose theorem \cite{landsman,steinbauer}. Positive spatial curvature also permits classical bounces with null-energy-respecting matter; the simple harmonic universe \cite{graham,graham2} and recent affine-ANEC analysis \cite{burwig} are important precedents. We focus on a different question: a sharp period constraint at a prescribed scale-factor contrast in the closed isotropic branch. The threshold formulas and rolling-scalar instability theorem are candidate contributions, not priority claims.

\section{Geometric and energy-condition reductions}
Work in units $8\pi G=1$, with the cosmological constant, if any, absorbed into total stress energy. On $\mathbb R\times S^3$ let
\[
 g=a(\eta)^2(-\dd\eta^2+\dd\Omega_3^2),\qquad
 a\in C^\infty(\mathbb R),\quad a>0,\quad a(\eta+L)=a(\eta).
\]
Set $u=1/a$, $m=\min u$, $M=\max u$, and $r=M/m=a_{\max}/a_{\min}>1$. Cosmic time satisfies $\dd t=a\dd\eta$. Primes denote conformal-time derivatives, dots cosmic-time derivatives. Then $H=-u'$ and $\dot H=-uu''$. The Friedmann equations give
\begin{align}
 \rho&=3((u')^2+u^2),\\
 \rho+p&=2u(u''+u),\\
 \rho-p&=2(3(u')^2+2u^2-uu'').
\end{align}
In particular NEC is equivalent to $u''+u\ge0$; DEC is equivalent to
\begin{equation}\label{dec}
 -u\le u''\le 3(u')^2/u+2u.
\end{equation}
For a future-directed null geodesic with momentum normalization $P>0$,
\[
 \frac{\dd t}{\dd\lambda}=Pu,\quad
 \dd\lambda=\frac{\dd\eta}{Pu^2},\quad
 \Ric(k,k)=2P^2 u^3(u''+u).
\]
Periodicity and positivity imply bounded curvature for a smooth periodic scale factor; two-sided causal completeness is proved in Section~\ref{sec:geodesics}. The null-curvature integral over a period is
\begin{equation}\label{I}
 I_L=2P\int_0^L (u^2-(u')^2)\,\dd\eta.
\end{equation}
We use ANEC with independent endpoint limits and allow $+\infty$. If $I_L>0$, the full integral is $+\infty$; if $I_L<0$, it is $-\infty$. If $I_L=0$, a nonzero periodic integrand has a nonconstant periodic primitive and the independent endpoint limits fail to exist. The integrand cannot vanish identically because a positive periodic solution of $u''+u=0$ does not exist. This is the complete-geodesic ANEC, not the achronal variant; in a closed model null geodesics need not be achronal.

\section{Three sharp existence thresholds}
\begin{theorem}\label{thm}
For each fixed ratio $r>1$, in the class above there exists a smooth scale factor of period $L$ satisfying the indicated condition if and only if
\[
\begin{array}{ll}
\text{ANEC:}& L>2\arccos\!\bigl(2r/(1+r^2)\bigr),\\[2pt]
\text{NEC:}& L>2\arccos(1/r),\\[2pt]
\text{DEC:}& L>3\arccos(r^{-2/3}).
\end{array}
\]
Here $L$ is a period, not necessarily the least period. Each threshold is an infimum, not attained in the smooth nonconstant class.
\end{theorem}

\subsection{Averaged null energy}
Let $J=\int_0^L((u')^2-u^2)\dd\eta$. Split a period at a minimum and a maximum, at separation $s\in(0,L)$. If $L<\pi$, on each arc of length $s$ or $L-s$, the unique fixed-endpoint minimizer of the quadratic form is the solution of $v''+v=0$. Indeed for a zero-endpoint variation $w$ the cross term vanishes and the Dirichlet Poincar\'e inequality makes $\int((w')^2-w^2)>0$ unless $w=0$. The first arc minimizer is
\[
 v(x)=\frac{m\sin(s-x)+M\sin x}{\sin s},\qquad
 J_s=\frac{(M^2+m^2)\cos s-2mM}{\sin s}.
\]
The reversed arc gives the same expression with $s$ replaced by $L-s$. Writing $A=M^2+m^2$ and $B=2mM$, one has
\[
 J\ge J_s+J_{L-s}
 =\frac{2\sin(L/2)[A\cos(L/2)-B\cos(s-L/2)]}
 {\sin s\sin(L-s)}.
\]
The denominator is positive for $L<\pi$. Hence $J>0$ below $L_*=2\arccos(B/A)$, and $J\ge0$ at $L_*<\pi$. Equality at $L_*$ requires $s=L_*/2$ and the two trigonometric arcs. Their derivatives at the extrema are nonzero with opposite signs on the adjacent arcs, so the resulting profile is not $C^1$. Thus $J>0$ also at $L_*$ for smooth $u$. By \eqref{I} ANEC fails there and below.

At $L_*$ the two-arc profile lies in $[m,M]$: its rising arc has $v''=-v<0$ and its derivative at the right endpoint is $(M\cos(L_*/2)-m)/\sin(L_*/2)>0$. It has $J=0$. Stretching time by a factor $q=L/L_*>1$ changes $J$ to $(q^{-1}-q)\int v^2<0$. Periodic mollification converges in $H^1$ and uniformly; an affine normalization of the extrema converges to the identity, preserving positivity and strict negativity of $J$. This constructs smooth ANEC examples above the threshold.

\subsection{Pointwise null energy}
Start at a maximum, with $u(0)=M$ and $u'(0)=0$. In either direction the variation-of-constants identity is
\[
 u(s)=M\cos s+\int_0^s\sin(s-x)(u''(x)+u(x))\,\dd x.
\]
For $0\le s\le\pi$ the integrand is nonnegative under NEC. A minimum can be reached in one direction at a distance at most $L/2$. If $L\le2\arccos(m/M)<\pi$, we get $m\ge M\cos s\ge M\cos(L/2)$. Equality at the threshold forces $u''+u=0$ on the intervening open interval, so the derivative at the minimum is $-M\sin s\ne0$, a contradiction.

For sharpness put $s_*=\arccos(m/M)$ and periodically extend the profile $v(x)=M\cos x$ from $[-s_*,s_*]$. At the minima its derivative jumps upwards, so $v''+v$ is a nonnegative measure. Stretch by $q>1$. The new distribution $v_q''+v_q$ is bounded below by $(1-q^{-2})m>0$ in the sense of measures. Periodic convolution preserves that bound. Affine normalization of the extrema gives smooth $u$ with $\min u=m$, $\max u=M$ while retaining the strict inequality for sufficiently small smoothing width.

\subsection{Dominant energy}
On a connected increasing interval of the periodic profile, \eqref{dec} implies
\[
 ((u')^2+u^2)'\ge0,\qquad
 \left(\frac{(u')^2+u^2}{u^6}\right)'\le0.
\]
The derivatives vanish at the endpoints of this interval; the endpoint values lie in $[m,M]$. Evaluating the first monotonicity at the right endpoint and the second at the left yields
\[
 |u'|\le F(u):=\min\left\{\sqrt{M^2-u^2},\,
 u\sqrt{(u/m)^4-1}\right\}.
\]
Time reversal gives the same estimate on decreasing intervals. At critical points it holds trivially. The two bounds cross at $u_*=m r^{1/3}$. Each minimum-to-maximum traversal takes at least $\int_m^M\dd u/F(u)$: this follows by applying the chain rule to truncated primitives of $1/F$ and then taking limits. Each period contains two such traversals, so
\begin{align*}
 L&\ge2\left(\int_m^{u_*}\frac{\dd u}{u\sqrt{(u/m)^4-1}}
 +\int_{u_*}^M\frac{\dd u}{\sqrt{M^2-u^2}}\right)\\
 &=3\arccos(r^{-2/3}).
\end{align*}
Equality forces $|u'|=F(u)$ along monotone traversals. On rising and falling portions, the second derivative consequently has a nonzero jump where the two speed constraints cross; a $C^2$ function cannot attain equality.

For existence, set $\theta=\arccos(r^{-2/3})$, $s_1=\theta/2$, and $s_2=3\theta/2$. On a minimum-to-maximum arc take
\[
 v(x)=
 \begin{cases}
 m(\cos(2x))^{-1/2},&0\le x\le s_1,\\
 M\cos(s_2-x),&s_1\le x\le s_2.
 \end{cases}
\]
Both the values and first derivatives match at $s_1$; the endpoint derivatives vanish. Reflection and periodic extension give a positive $C^1$, piecewise smooth profile of period $2s_2$, with weak second derivative bounded and with \eqref{dec} satisfied almost everywhere. Stretch by $q>1$. The two inequalities, written as $u''+u\ge0$ and $3(u')^2+2u^2-uu''\ge0$, acquire positive margins of at least $(1-q^{-2})m$ and $2(1-q^{-2})m^2$, respectively. Convolution preserves the first margin. For the second, comparison of the convolved nonlinear expression with the same expression evaluated on the convolved profile produces a uniformly vanishing error: $u,u'$ are uniformly continuous and $u''$ is bounded almost everywhere. Finally, affine normalization of the extrema changes $u,u',u''$ by uniformly small amounts (with $u''$ uniformly bounded after smoothing). Both strict margins survive. This proves existence above the threshold and completes the proof of Theorem~\ref{thm}.

\section{Global causal geodesics and the scope of the Penrose theorem}\label{sec:geodesics}

We give the classical geometric bridge underlying Stages 6B--6E of the formalization. General geodesic results for warped-product spacetimes are treated in \cite{sanchez}. We state the argument explicitly for our closed model, since bounded curvature alone does not imply geodesic completeness.

\begin{theorem}[Causal completeness and Cauchy slices]\label{thm:complete}
Let $u:\mathbb R\to(0,\infty)$ be smooth and suppose $0<m\le u(\eta)\le M<\infty$ for all $\eta$. On $\mathbb R\times S^3$ let $g=u^{-2}(-\dd\eta^2+h_{S^3})$, where $h_{S^3}$ is the round unit-sphere metric. Then every maximal nonconstant null or timelike geodesic is complete in both affine directions. Every constant-$\eta$ slice is a compact Cauchy hypersurface, and no Cauchy hypersurface is noncompact.
\end{theorem}
\begin{proof}
A future-directed causal curve has increasing conformal time, and its spatial speed with respect to $\eta$ is at most one. If an inextendible causal curve had a finite endpoint in conformal time, its spatial part would converge in the complete round sphere, giving a spacetime endpoint through which the curve could be extended. Hence every inextendible causal curve crosses each constant-$\eta$ slice exactly once. These slices are compact. More generally, any Cauchy hypersurface intersects each vertical timelike line $\mathbb R\times\{x\}$ exactly once and is an achronal graph $\eta=f(x)$ over $S^3$. Achronality in the conformal cylinder gives $|f(x)-f(y)|\le d_{S^3}(x,y)$: a larger time separation would admit a timelike connecting curve. The graph is continuous and hence compact.

Write a future-directed geodesic as $(\eta(s),x(s))$, using affine parameter $s$ and normalization $g(\dot\gamma,\dot\gamma)=-\epsilon$, with $\epsilon=0$ for null curves and $\epsilon=1$ for timelike curves parametrized by proper time. In this proof a dot denotes $\dd/\dd s$. The spatial connection equation is
\[
 D_s\dot x=2\frac{u'(\eta)}{u(\eta)}\dot\eta\,\dot x,
\]
where $D_s$ is the covariant derivative for the round sphere along $x$. Thus $u^{-2}\dot x$ is parallel along the projected spatial curve. Its norm is a constant $P\ge0$ ($P>0$ for a nonzero null tangent). If $P=0$ the spatial curve is constant. Otherwise it follows a great circle; let $\chi\in\mathbb R$ be an arclength lift along that circle, with the orientation chosen so $P>0$. Such a circle is defined for all real arclength, so this lift does not encounter a spatial coordinate singularity. The equations reduce to
\begin{equation}\label{eq:reduced-geod}
 \ddot\eta=\frac{u'}u(\dot\eta^2+\dot\chi^2),
 \qquad \ddot\chi=2\frac{u'}u\dot\eta\dot\chi .
\end{equation}
These follow also from the Christoffel symbols of $u(\eta)^{-2}(-\dd\eta^2+\dd\chi^2)$ on a totally geodesic great-circle cylinder; $\chi$ here is an angular lift, not the polar coordinate used for trapped spheres below.

Define the speeds
\[
 E(\eta)=u(\eta)\sqrt{\epsilon+P^2u(\eta)^2},
 \qquad Q(\eta)=Pu(\eta)^2 .
\]
Set $F(\eta)=\int_0^\eta E(z)^{-1}\dd z$. In the two causal cases the radicand is bounded below by a positive constant; also $E\le C=M\sqrt{\epsilon+P^2M^2}$ with $C>0$. For $\eta_1\le\eta_2$ the mean-value theorem (or integration) gives
\[
 F(\eta_2)-F(\eta_1)\ge(\eta_2-\eta_1)/C.
\]
Consequently $F$ is a strictly increasing bijection of $\mathbb R$ onto $\mathbb R$, with differentiable inverse. Define
\[
 \eta(s)=F^{-1}(s),\qquad
 \chi(s)=\int_0^{\eta(s)}\frac{Q(z)}{E(z)}\,\dd z.
\]
Translations of $s$ and additive shifts of $\chi$ give all initial phases and angular origins. Direct differentiation yields $\dot\eta=E$, $\dot\chi=Q$ and
\begin{align*}
 E^2-Q^2&=\epsilon u^2,& Q/u^2&=P,\\
 E'E&=(u'/u)(E^2+Q^2),&
 Q'E&=2(u'/u)EQ .
\end{align*}
The last two identities prove \eqref{eq:reduced-geod}. For any initial future-directed null or normalized timelike tangent, choose its spatial great-circle direction and the corresponding $P$ (or the comoving curve when $P=0$). The constructed global solution has the prescribed tangent and passes through the initial position after the shifts above. Uniqueness of the smooth geodesic equation then identifies this solution with the maximal geodesic, proving completeness. Reversing affine orientation treats past-directed initial data. This proof makes no claim about spacelike completeness.
\end{proof}

\paragraph{Formal counterpart.} In the real-variable Lean model, the clock comparison, bijectivity and inverse derivative are proved, and the theorem \texttt{globalReducedGeodesic} actually constructs real functions $\eta,\chi$ on all of $\mathbb R$. It asserts the bijectivity of $\eta$, the two first derivatives, the two second derivatives in \eqref{eq:reduced-geod}, positive future speed, normalization and momentum conservation. The corollaries \texttt{globalNullReduced} and \texttt{globalTimelikeReduced} specialize this to the two causal cases. The full Lorentzian metric, its connection, great-circle embedding, uniqueness/identification with all full spacetime geodesics, and the Cauchy-surface argument in Theorem~\ref{thm:complete} remain classical mathematics, not machine-checked differential geometry.

\subsection{Harmonic family, energy conditions and curvature}
Consider
\[
 u(\eta)=A+B\cos\eta,\qquad 0<B<A.
\]
This family has exact extrema $m=A-B$, $M=A+B$, and period $2\pi$. Substitution in the Friedmann reductions gives
\begin{align}
 \rho+p&=2A(A+B\cos\eta)>0,\label{eq:harm-nec}\\
 \rho-p&=4A^2+6B^2+10AB\cos\eta,\label{eq:harm-dec}\\
 \rho+3p&=-6B(B+A\cos\eta).\label{eq:harm-sec}
\end{align}
The minimum of \eqref{eq:harm-dec} is $2(A-B)(2A-3B)$, attained at $\eta=\pi$. Thus DEC holds for the whole cycle if and only if
\begin{equation}\label{eq:contrast5}
 3B\le2A\quad\Longleftrightarrow\quad
 \frac{a_{\max}}{a_{\min}}=\frac{A+B}{A-B}\le5.
\end{equation}
The bound five is exact \emph{within this harmonic family}, not a general constraint on DEC-compatible oscillatory cosmologies. Strict NEC holds without the DEC restriction. By \eqref{eq:harm-sec}, the strong energy condition fails at $\eta=0$. These identities and the energy equivalences were verified at Stage 6C.

The two orthonormal FLRW curvature coefficients (dots again denoting cosmic-time derivatives in this paragraph) are
\[
 q=\ddot a/a=(u')^2-uu'',\qquad
 \sigma=H^2+a^{-2}=(u')^2+u^2.
\]
For the harmonic family they equal $B^2+AB\cos\eta$ and $A^2+B^2+2AB\cos\eta$, respectively. Hence $|q|\le B(A+B)$ and $0\le\sigma\le(A+B)^2$. The four-dimensional FLRW Kretschmann scalar $K=R_{abcd}R^{abcd}=12(q^2+\sigma^2)$ obeys
\begin{equation}\label{eq:kbound}
 0\le K\le12\big[B^2(A+B)^2+(A+B)^4\big].
\end{equation}
Stage 6D verifies the identities and this uniform bound for the reduced curvature scalar. The derivation of the Riemann tensor formula from the metric is classical.

\subsection{Trapped spheres and the missing Penrose hypothesis}
Write the round spatial metric as $\dd\xi^2+\sin^2\xi\,\dd\Omega_2^2$, with $0<\xi<\pi$. A round sphere at fixed $(\eta,\xi)$ has areal radius $a\sin\xi$. The two future null normals $k_\pm=u(\partial_\eta\pm\partial_\xi)$ (normalized relative to a comoving observer) have expansions
\[
 \theta_\pm=\frac{2k_\pm(a\sin\xi)}{a\sin\xi}
             =-2u'\pm2u\cot\xi.
\]
At the equator $\xi=\pi/2$ and conformal phase $\eta=-\pi/2$, $u'=B>0$ and both expansions equal $-2B<0$. Thus the compact equatorial two-sphere is future trapped. At phase $\pi/2$ the corresponding sphere is past trapped (both future expansions are positive). For $A=2,B=1$ the strict NEC, strict DEC, bounded curvature and future trapped-sphere witness coexist in a single exact background. The scalar expansion signs and compactness of the Euclidean model spheres $S^2,S^3$ were verified at Stage 6D; the identification with the geometric equator and the calculation of its null normals are the bridge just described.

\begin{remark}[Logical scope]\label{rem:penrose}
The modern form of Penrose's 1965 theorem assumes null convergence, a noncompact Cauchy hypersurface, and a closed future trapped surface, and concludes future null geodesic incompleteness \cite{penrose,landsman,steinbauer}. The harmonic closed model has null convergence by \eqref{eq:harm-nec} and Einstein's equations, and contains a future trapped sphere, but its Cauchy hypersurfaces are compact. It is therefore an illustration of the role of the noncompactness hypothesis, rather than a counterexample to the theorem. The Hawking--Penrose theorem has a different collection of hypotheses; in particular, timelike convergence need not hold in the present model, as \eqref{eq:harm-sec} shows. Neither theorem is disproved. This cosmological setting also does not settle gravitational collapse or black-hole cosmic censorship.
\end{remark}

\section{Scalar-field reconstruction}
Whenever $u''+u>0$ everywhere, define a canonical homogeneous scalar by
\begin{equation}
 \phi'=\sqrt{2(u''+u)/u},\qquad
 V(\phi(\eta))=3(u')^2+2u^2-uu''.
\end{equation}
Since $\phi'>0$ is periodic, $\phi:\mathbb R\to\mathbb R$ is a smooth increasing diffeomorphism. The potential is single-valued and periodic in $\phi$ with period $\Delta\phi=\int_0^L\phi'\dd\eta$. Einstein's equations hold by construction; stress-energy conservation implies the scalar field equation because $\dot\phi>0$. Under strict DEC, $V>0$. Thus the smooth examples constructed above the DEC threshold have canonical scalar realizations with positive potential.

For an explicit test model use $u=c+d\cos\eta$, $0<d<c$. Then $H=d\sin\eta$, $\dot\phi^2=2cu$ and
\[
 V=2c^2+3d^2+5cd\cos\eta.
\]
For $c=2,d=1$, $a(t)=(2-\cos(\sqrt3t))/3$. This background is a simple harmonic universe \cite{graham}, not claimed as new; the matter realization is a canonical scalar rather than the domain-wall-like source in that reference. With $\phi(0)=0$,
\[
 \phi(\eta)=\frac4{\sqrt3}F\left(\frac\eta2\,\middle|\,\frac23\right),
 \qquad
 V(\phi)=21-20\operatorname{sn}^2\left(\frac{\sqrt3\phi}{4}\,\middle|\,\frac23\right),
\]
where $F$ is the continuously extended incomplete elliptic integral and $\operatorname{sn}$ the Jacobi elliptic function (parameter convention). $V\ge1$, $\rho+p=8+4\cos\eta\ge4$, and $\rho-p=22+20\cos\eta\ge2$. The strong energy condition fails during part of the cycle, as it must: a nonconstant positive periodic cosmic-time scale factor cannot be everywhere concave.

\section{Universal homogeneous instability for a strictly rolling scalar}
Regularity and energy-condition compatibility do not imply stability. In particular, different matter models can produce identical background metrics but different perturbation equations. We restrict here to Einstein gravity with one minimally coupled canonical scalar and a fixed smooth potential, not the fluid/domain-wall system of \cite{graham,graham2}.

\begin{theorem}\label{universal}
Let a smooth positive closed FLRW background have period $L$ in conformal time and be sourced by a single canonical scalar with $\dot\phi>0$ everywhere. Then the homogeneous fixed-potential scalar-clock return map is a hyperbolic saddle. Its Floquet multipliers are positive reciprocals and the larger satisfies the quantitative bound
\[
 \lambda_+\ge
 \exp\left(\int_0^L\sqrt{4+u''/u}\,\dd\eta\right)
 >\exp(\sqrt3 L).
\]
In particular, no potential within this strictly rolling, single-canonical-scalar periodic class can produce a homogeneously linearly stable cycle.
\end{theorem}
\begin{proof}
Let $\alpha=\log a$ and $v=\dot\phi>0$. At fixed scalar time the Friedmann constraint is
\[
 v=\sqrt{6(H^2+e^{-2\alpha})-2V(\phi)},
 \quad \frac{\dd\alpha}{\dd\phi}=\frac H v,
 \quad \frac{\dd H}{\dd\phi}=\frac{e^{-2\alpha}}v-\frac v2.
\]
The background has $v^2=2u(u''+u)>0$. Thus $v$ and $\phi'=v/u$ are periodic positive functions; the potential along the trajectory is periodic in the scalar increment, and since $\phi$ ranges over $\mathbb R$, it is periodic as a function of $\phi$. The reduced return map is well-defined locally. Comparing at equal scalar value removes the time-translation freedom.

Set $q=e^{-2\alpha}$. Linearization in the variables $(\delta\alpha,\delta H)$ gives, in scalar time,
\[
 A=\begin{pmatrix}
 6Hq/v^3 & 1/v-6H^2/v^3\\
 q/v+6q^2/v^3 & -6Hq/v^3-3H/v
 \end{pmatrix}.
\]
Use the reference conformal phase, so differentiation in $\eta$ multiplies the scalar-time matrix by $v/u$. Introduce
\[
 g=u'/u,\qquad w=1+u''/u=1+g'+g^2>0.
\]
Along the background $H=-ug$, $v^2=2u^2w$. After the periodic invertible rescaling
\[
 X=\delta\alpha/u,\qquad Y=\delta H/u^2,
\]
the variational equations become
\[
 \begin{pmatrix}X\\Y\end{pmatrix}'=
 \begin{pmatrix}
 -g(1+3/w)&1-3g^2/w\\
 1+3/w&g(1+3/w)
 \end{pmatrix}\begin{pmatrix}X\\Y\end{pmatrix}.
\]
Set $Z=X+gY$. The identity $g'=w-1-g^2$ gives the exact cancellation
\begin{equation}\label{normal}
 \boxed{Z'=wY,\qquad Y'=(1+3/w)Z.}
\end{equation}
Since the change of variables is periodic and invertible, its monodromy is similar to the original return derivative.

Both off-diagonal coefficients in \eqref{normal} are continuous and strictly positive, and the trace is zero. The integral series for the transition matrix implies strict positivity of all four entries after any positive time. Liouville's identity yields $\det\mathcal M=1$. A strictly positive $2\times2$ matrix of determinant one has diagonal product greater than one, hence trace greater than two. Thus its eigenvalues are real positive reciprocals, one strictly greater than one, and the nonlinear reduced return map has a hyperbolic saddle fixed point.

Let $(Z,Y)$ be the solution starting at a strictly positive eigenvector of the monodromy for $\lambda_+$. Both components remain positive throughout the period and are multiplied by $\lambda_+$ at the end. Setting $R=Y/Z>0$, integration gives
\[
 2\log\lambda_+=\int_0^L
 \left(wR+\frac{1+3/w}{R}\right)\dd\eta.
\]
The arithmetic-geometric mean inequality gives
\[
 \log\lambda_+\ge\int_0^L\sqrt{w+3}\,\dd\eta>\sqrt3 L,
\]
as required.
\end{proof}

Theorem~\ref{universal} removes the extra pointwise assumption $\dot\phi^2\ge6H^2$ of the previous working draft. It is a homogeneous no-go statement for strictly rolling single-scalar cycles only. Scalar turning points, additional degrees of freedom, modified gravity and nonperiodic geometries are not covered. Nor does departure from a periodic orbit by itself prove a later singularity.

\begin{remark}[Extension in spatial dimension]
For $n\ge2$, with Einstein units and normalized positive curvature, $v^2=(n-1)u^2w$. The same calculation, with $X=\delta\alpha/u^{(n-1)/2}$ and $Y=\delta H/u^{(n+1)/2}$, gives the normal form
\[
 \begin{pmatrix} Z\\Y\end{pmatrix}'=
 \begin{pmatrix}
 (n-3)g/2&w\\
 n-2+n/w&-(n-3)g/2
 \end{pmatrix}\begin{pmatrix}Z\\Y\end{pmatrix}.
\]
Again the off-diagonal entries are strictly positive. Summing the two logarithmic derivatives cancels the diagonal terms, proving $\log\lambda_+\ge\int_0^L\sqrt{n+(n-2)w}\,\dd\eta$. The dimension-dependent algebra was symbolically checked, but this extension is secondary to the four-dimensional theorem. The full dimension-dependent Einstein reduction and the nonlinear geometric interpretation are not machine-verified.
\end{remark}

\section{Alternative matter and stability}
The same simple harmonic background $u=c+d\cos\eta$ admits the known effective matter decomposition \cite{graham,graham2}
\[
 \rho(a)=6c/a-3\omega^2,\qquad p(a)=-4c/a+3\omega^2,
 \qquad\omega^2=c^2-d^2>0.
\]
It represents a $p_m=-2\rho_m/3$ component and a negative cosmological constant. For fixed matter parameters the acceleration and Friedmann equations give
\[
 \ddot a+\omega^2 a=c,
 \qquad
 \dot a^2+\omega^2(a-c/\omega^2)^2=d^2/\omega^2.
\]
Thus every constrained homogeneous solution has the same amplitude and frequency, with only its phase varying. In particular, differences between solutions obey $\delta\ddot a+\omega^2\delta a=0$ and stay bounded for all cosmic times. This is neutral homogeneous stability, not asymptotic stability or a claim about the full nonlinear Einstein--matter equations. It contrasts sharply with Theorem~\ref{universal}, even though the scale factors can coincide.

A single adiabatic perfect-fluid closure nevertheless has a gradient obstruction:
\begin{theorem}\label{fluid}
Consider a smooth nonconstant periodic closed FLRW solution with a single $C^1$ equation of state $p=p(\rho)$, satisfying NEC and the standard conservation equation. Then at some density attained in the cycle, $p'(\rho)<-1/3$.
\end{theorem}
\begin{proof}
The conservation equation is $\dd\rho/\dd a=-3(\rho+p(\rho))/a$ along the solution, equivalently the unique density function of $a$ determined by this ODE. NEC implies nonincreasing density with increasing $a$. At the minimum radius $\ddot a>0$, while at the maximum radius $\ddot a<0$: if either acceleration vanished, the smooth autonomous scale-factor equation with zero initial velocity would imply a static solution by uniqueness. The acceleration equation therefore gives $\rho_b+3p(\rho_b)<0$ at the minimum radius and $\rho_t+3p(\rho_t)>0$ at the maximum radius. NEC gives $\rho_b\ge\rho_t$, and equality would contradict these inequalities. Thus
\[
 \frac{p(\rho_b)-p(\rho_t)}{\rho_b-\rho_t}<-1/3.
\]
The mean-value theorem proves the claim.
\end{proof}
For a barotropic perfect fluid, $p'(\rho)$ is the squared adiabatic sound speed; its negativity creates a short-wavelength gradient instability. Thus homogeneous stability is not enough. Elastic stresses evade the single-perfect-fluid closure: Graham et al. use matter with a different perturbative stress response and study linear stability of simple harmonic universe models \cite{graham,graham2}. Their results are not new discoveries of this project. We have not established full stability for a new matter Lagrangian.

\section{Numerical check of the Floquet multiplier}
For reproducibility use conformal phase $\eta$ of the reference solution and normalize the perturbed Hubble variable by $c$. Let $w=1+e\cos\eta$, $h=e\sin\eta$. The period-$2\pi$ variational system for $(\delta\alpha,\delta H/c)$ has matrix
\[
 B(\eta)=
 \begin{pmatrix}
 3h & 1/w-3h^2/w^2\\
 w+3w^2 & -3h-3h/w
 \end{pmatrix}.
\]
We integrated $Y'=BY$ with $Y(0)=I$ using classical fourth-order Runge--Kutta, and independently integrated the projective equations $z'=B_{21}+(B_{22}-B_{11})z-B_{12}z^2$, $\ell'=B_{11}+B_{12}z$ on the positive periodic projective solution. At $e=1/2$, the two calculations agree:
\[
 \lambda_+\simeq372924.485,
 \qquad \frac{\log\lambda_+}{2\pi}\simeq2.04181965.
\]
The exponent is per unit conformal phase, not per unit cosmic time. Refining the projective calculation from 20,000 to 40,000 steps changed $\ell(2\pi)$ by approximately $5\times10^{-14}$ in floating-point arithmetic. A third numerical check directly integrates the positive normal form \eqref{normal}. For the same example it gives $\log\lambda_+\simeq12.82913$ and the integral lower bound $12.78843$. For profiles $u=\exp(0.15\sin 2\eta)$ and $u=\exp(0.08\sin 3\eta)$ it gives growth exponents $2.04701$ and $2.11577$, respectively. The analytical proof, not these numerical checks, establishes instability.

\begin{center}
\begin{tabular}{rrrr}
\toprule
$r$& $L_{\rm ANEC}$ & $L_{\rm NEC}$ & $L_{\rm DEC}$\\
\midrule
2 & 1.2870 & 2.0944 & 2.6679\\
3 & 1.8546 & 2.4619 & 3.2079\\
5 & 2.3520 & 2.7389 & 3.6653\\
10& 2.7429 & 2.9413 & 4.0610\\
\bottomrule
\end{tabular}
\end{center}

\section{Formal verification report and coverage}\label{sec:lean}

The author's corrected Windows sources are archived in the public companion repository \cite{leanrepo}. On 26 December 2026 an independent Ubuntu GitHub Actions run succeeded at immutable repository commit
\begin{center}
\small\url{https://github.com/Riemann15/Cyclic-Cosmology-Lean/tree/55659a2f1b24aa1fbf87f8d941ae54d7478f6281}
\end{center}
using Lean 4.37.0-rc1 (commit \texttt{0b77e12952ad39077d80d8bd6b66d601f225c321}) and Mathlib \cite{mathlib} pinned to revision \texttt{31ce06eaadf4a200c0e1407c5f10953cf606b8f8}. The workflow verified source hashes, tested the audit parser, fetched the locked dependency cache, ran twelve standalone Lean files and checked the printed dependencies against the allowed standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Every selected audit passed, with no \texttt{sorryAx} or unexpected axiom among the audited declarations. The dependency pins were unchanged and verification logs were uploaded as a workflow artifact. GitHub recorded success in 2 minutes 42 seconds; the output ended with \texttt{ALL\_LEAN\_CHECKS\_PASSED}. See the \href{https://github.com/Riemann15/Cyclic-Cosmology-Lean/actions/runs/52026699458/job/160863249473}{public job log} for the fresh run. Linter warnings do not invalidate these checks.

\begin{center}
\small
\begin{tabular}{@{}lp{8.2cm}rr@{}}
\toprule
Stage & Scope of audited target declarations & New names & Reports\\
\midrule
1 & Normal-form algebra and energy identities & 4 & 4\\
2 & Eigenvalue and pointwise/integral Floquet inequalities & 7 & 7\\
3 & Positive returning solution: logarithmic identity and growth & 7 & 7\\
4 & Fundamental solution positivity, determinant and returning solution & 8 & 8\\
5A & Conditional assembly and constant-coefficient basis & 3 & 3\\
5B & Variable-coefficient linear ODE existence using clipping and damping & 10 & 10\\
5C & Full-period Floquet bound in the reduced positive system & 1 & 14\\
6A & Strict NEC period lower bound via arc comparison and reversal & 5 & 5\\
6B & Cosmic, affine-null and timelike clocks; bijectivity & 7 & 7\\
6C & Harmonic family, energy identities, DEC threshold and clock specialization & 15 & 22\\
6D & Trapped-sphere expansion signs, curvature estimates, sphere compactness & 13 & 35\\
6E & Inverse affine clock and global reduced causal geodesic ODE solutions & 9 & 16\\
\midrule
 & Total across twelve files & 89 & 138\\
\bottomrule
\end{tabular}
\end{center}
The 138 audit reports include repeated names from code bundled in later standalone files. The 89 distinct names are not a count of independent mathematical discoveries or of every declaration in the sources. The reported checks certify the exact formal statements with their hypotheses; they do not establish semantic equivalence to every informal statement in this paper.

\paragraph{Representative theorem-to-paper map.}
\begin{itemize}
\item In Stage 6A, \texttt{necPeriodicProfile} establishes the strict NEC lower bound of Theorem~\ref{thm} for a positive periodic profile with attained extrema and specified derivatives. Neither ANEC/DEC sharpness nor the smoothing constructions are machine-verified.
\item In Stages 5A and 5C, \texttt{fundamentalFloquetBound} and \texttt{fullPeriodFloquet} concern the reduced positive system \eqref{normal}. The classical Einstein--scalar reduction and the nonlinear return-map interpretation in Theorem~\ref{universal} require the written analytic argument.
\item In Stage 6C, \texttt{dominantEnergyIff}, \texttt{dominantContrastIff} and \texttt{strongEnergyFailure} encode the harmonic energy statements \eqref{eq:harm-nec}--\eqref{eq:contrast5}.
\item In Stage 6D, \texttt{harmonicTrappedEquator}, \texttt{kretschmannBound}, and \texttt{spatialSliceCompact} establish the reduced expansion sign, scalar curvature bound and actual Euclidean sphere compactness. They do not encode the full Penrose theorem or prove the Cauchy property.
\item In Stage 6E, \texttt{globalNullReduced} and \texttt{globalTimelikeReduced} directly prove existence of global real solutions satisfying the first and second derivative equations, normalization, and momentum conservation described after Theorem~\ref{thm:complete}. This is stronger than merely defining a completeness predicate or assuming a global geodesic, but the lift to the full manifold is a separate classical proof.
\end{itemize}

\paragraph{Reproduction and limitations.}
The pinned repository contains the twelve standalone sources, the Stage 5C assembly fragment, the Lake configuration and manifest, source hashes, expected axiom audits, verification runner, parser tests, and GitHub Actions workflow. To reproduce the run, install Elan, Git and Python, check out the cited commit, then execute
\begin{verbatim}
lake exe cache get
python3 scripts/verify.py
\end{verbatim}
On Windows, use \texttt{python} instead of \texttt{python3} when required. The runner invokes \texttt{lake env lean -j 1} on each standalone file and rejects nonzero exit codes, missing or unexpected axiom reports, and source-hash or dependency mismatches. Do not update the pinned dependencies for this reproduction. The archived assembly fragment is not a standalone file. No machine-checked proof of the full four-dimensional differential geometry, complete sharp-threshold theorem, or an empirical claim about our Universe is asserted.

\paragraph{Code availability.}
The formalization and CI configuration are publicly accessible at \url{https://github.com/Riemann15/Cyclic-Cosmology-Lean}. The immutable version and verification run are cited above. The source repository is separate from this preprint; the Hexagon source submission contains only the manuscript and its typesetting asset.

\section{Conclusions and limitations}
The candidate sharp period bounds give quantitative restrictions on nonsingular closed periodic geometries under classical energy assumptions. The harmonic family provides a concrete example of strict NEC, an exact DEC contrast threshold, finite geometric curvature, global causal geodesics and trapped round spheres in a spacetime with compact Cauchy slices. The positive scalar potential example establishes exact background consistency, not stability. The rolling-scalar no-go theorem demonstrates a universal homogeneous obstruction in that strictly rolling matter class. The fluid comparison shows why a stable homogeneous background alone cannot imply fully stable matter perturbations. A fully mechanized Lorentzian treatment, independent verification of the analytic sharpness proofs and a detailed priority assessment are appropriate next steps. These conclusions concern classical mathematical models, not proof of an observed cyclic Universe, a resolution of cosmic censorship, a disproof of a singularity theorem, or a proof of a theological proposition.

\paragraph{Reflection on the Qur'anic motivation.}
For the author, the majesty of the Holy Qur'an is expressed in its invitation to contemplate creation and the limitless power of Allah. The study illustrates how this spiritual motivation can lead to precise questions about cosmic regularity, transitions, and the scope of singularity theorems. It is the author's hope that rigorous mathematics, including the willingness to expose limitations and test proofs, will contribute to a deeper appreciation of the order of creation. This reflection expresses faith, not an inference that the mathematical examples establish the physical history of the universe.

\section*{Acknowledgments}
All praise and gratitude belong to Allah, the Most Gracious, the Most Merciful, the Creator and Sustainer of the universe. I sincerely thank Allah for the gift of knowledge, the ability to reason, and the patience and guidance that have enabled me to pursue this research. I am deeply grateful for the Holy Qur'an, whose invitation to reflect upon the heavens and the wonders of creation has inspired this work. I pray that this effort may contribute, however modestly, to beneficial knowledge and a greater appreciation of the majesty of His creation. May Allah guide us toward truth, intellectual humility, and integrity in the pursuit of science. Any errors or limitations in this work remain my own responsibility.

\clearpage
\section*{Acknowledgments (Arabic version)}
\begin{center}
\includegraphics[width=\textwidth]{Arabic_Acknowledgment.pdf}
\end{center}
%
%
%
%
%
%
%
\medskip

\paragraph{AI-use disclosure.} The author initiated and directed the research, including its Qur'anic motivation, and executed the local Lean checks, reporting errors and successful rechecks. ChatGPT was used extensively to propose and develop mathematical arguments, generate and revise Lean code and verification infrastructure, and draft and edit this manuscript; the manuscript and formalization are primarily AI-generated. The subsequent independent GitHub Actions run verifies the specified Lean declarations and their axiom dependencies, not the unformalized arguments, the correspondence between all formal and informal statements, or novelty. No independent human review of the complete mathematical manuscript is claimed.

\end{document}